\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[unicode,hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ind}{\mathbf 1}

\allowdisplaybreaks[2]
\title[High-confidence evaluation and logging design]{Minimax confidence radii and adaptive logging for off-policy evaluation without overlap}
\author{Eren Ercan}
\thanks{\textit{Email address:} \texttt{eren321@gmail.com}}
\date{}
\hypersetup{pdftitle={Minimax confidence radii and adaptive logging for off-policy evaluation without overlap},pdfauthor={Eren Ercan}}
\begin{document}
\begin{abstract}
For fixed independent logs, a Hellinger modulus gives the minimax radius for a signed policy contrast at error probability $e^{-t}$ up to uniform relative order $\log(t)/t$, sharp even with one action. We also allow the sampling policy to be chosen after every reward. A single convex program determines a fixed randomized logger that matches the optimal adaptive radius to first order, uniformly over sample sizes, available loggers and symmetric convex mean classes. No overlap condition is required. A small-deviation inequality under the adaptive midpoint law gives the converse.
\end{abstract}
\maketitle

\section{A confidence modulus}

Logger $i=1,\ldots,l$ gives $n_i\ge1$ independent pairs $(J,Y)$
with $J$ distributed on $d$ cells according to a known probability
vector $p_i$. All observations are independent, $|Y|\le1$ and
$\E[Y\mid J=j]=\theta_j$. Apart from these constraints the reward
laws are unrestricted. Let $K=-K$ be any nonempty compact convex
subset of $[-1,1]^d$. We estimate $\mu^\top\theta$, for a given
signed $\mu\in\R^d$ and unknown $\theta\in K$. In policy evaluation
a cell is a context-action pair and $\mu$ can be a target joint law
or the difference of two such laws. Rewards in $[0,1]$ are centered
and rescaled before use. Structural restrictions can include a
Lipschitz bound, linear subspace or kernel norm ball.

For $t>0$ let $R(t)$ be the infimum of all $r\ge0$ for which an
estimator, possibly randomized, has absolute error exceeding $r$
with probability at most $e^{-t}$ under every admissible law. Put
\begin{align}
 A_i(h)&=\sum_j p_{ij}\sqrt{1-h_j^2},\qquad
 F(h)=-\sum_i n_i\log A_i(h),\label{F}\\
 \rho(t)&=\max\{\mu^\top h:h\in K,\ F(h)\le t\},\label{rho}
\end{align}
with $-\log0=+\infty$. This is a convex optimization problem.
The quantities $\exp(-F(h))$ are the Hellinger affinities between
the binary reward experiments with conditional means $h$ and $-h$.

\begin{theorem}\label{main}
For every $t\ge10$, put $s=t-\tfrac32\log t-5$. Then
\[
 (1-1/t)\sqrt{s/t}\,\rho(t)\ \le\ R(t)\
 \le\ \rho(t+\log2)\ \le\ \sqrt{1+(\log2)/t}\,\rho(t).
\]
The middle upper bound holds for every $t>0$ and uses a linear
estimate. Uniformly over the stated models, the worst relative
error of approximating $R(t)$ by $\rho(t)$ has order $\log(t)/t$
as $t\to\infty$ when $\rho(t)>0$.
\end{theorem}

Juditsky and Nemirovski \cite{JN} relate confidence radii for linear
functionals to Hellinger affinity by convex programming, with a
constant-factor comparison to minimax risk. The upper construction
below is a specialization of that method. For off-policy evaluation,
Wang, Agarwal and Dud\'ik \cite{W} study mean squared error in
contextual bandits. Mou et al.\ \cite{M} give a local minimax
analysis without overlap for convex symmetric function classes.
Our refinement concerns the small failure probability limit,
uniformly allowing the whole design and function class to vary.
The lower bound needs almost the full negative logarithm of affinity
as a testing exponent. Squaring the affinity would lose a fixed
factor in the radius.

\section{An estimator and an upper certificate}

Write $\sigma_K(v)=\max_{h\in K}v^\top h$. In the following
formula products, powers and hyperbolic functions of vectors are
coordinatewise. Write $S_j$ for the sum of rewards logged in cell $j$.

\begin{proposition}\label{certificate}
Take arbitrary $a_i>0$, $\lambda>0$ and $w\in\R^d$. Put
$b_j=\sum_i n_i p_{ij}/a_i$. The estimate $w^\top S/\lambda$
has failure probability at most $2e^{-u}$ at radius
\begin{equation}\label{bound}
 \frac{u+\sum_i n_i(\log a_i-1)+b^\top\cosh w+
              \sigma_K(b\sinh w-\lambda\mu)}{\lambda}.
\end{equation}
For $u>0$ one can attain $\rho(u)$ by this bound or use the zero
estimate at the same radius.
\end{proposition}

\begin{proof}
For either sign, convexity between the two possible reward endpoints
gives
\[
 \log\E_\theta e^{\pm w^\top S}
 \le\sum_i n_i\log\sum_j p_{ij}(\cosh w_j\pm\theta_j\sinh w_j).
\]
Use $\log z\le\log a_i+z/a_i-1$, subtract the signed target times
$\lambda$, and use symmetry of $K$. Exponential Markov bounds give
\eqref{bound}.

If $\rho(u)=\sigma_K(\mu)$, zero suffices. Otherwise choose a maximizer
$h$ of \eqref{rho} at $u$. There is a finite $\lambda>0$ such that
$h$ maximizes $\lambda\mu^\top h-F(h)$ over $K$, with $F(h)=u$.
Indeed $\rho$ is concave and nondecreasing by convexity of $F$.
A supporting slope at $u$ is finite and positive, since dilating
every point of $K$ slightly toward zero gives finite $F$, so that
$\sup_{v>0}\rho(v)=\sigma_K(\mu)$. Take the reciprocal slope.
No observed coordinate can have $|h_j|=1$. Scaling $h$ down by
$1-\epsilon$ would gain at least a constant times $\sqrt\epsilon$
in $-F$ at a cost of order $\epsilon$.

Take $a_i=A_i(h)$ and $w_j=\operatorname{arctanh}h_j$ on observed
cells, zero elsewhere. Then $\nabla F(h)=b\sinh w$, with zero
entries off support. Optimality and symmetry give
\[
 \sigma_K(b\sinh w-\lambda\mu)
      =(\lambda\mu-b\sinh w)^\top h .
\]
As $b^\top(\cosh w-h\sinh w)=\sum_i n_i$, substitution gives
\eqref{bound} equal to $\mu^\top h$.
\end{proof}

For $0\le c\le1$, $F(ch)\le c^2 F(h)$ by convexity in the squared
coordinates. Thus $\rho(c^2t)\ge c\rho(t)$ for $c>0$.
This proves the upper half of Theorem~\ref{main}.

\section{Testing at nearly the affinity exponent}

\begin{lemma}\label{test}
For $t\ge10$ suppose $F(h)\le t$ and $|h_j|\le1-1/t$ on observed
cells. With independent binary rewards in $\{-1,1\}$ of means
$h,-h$, the minimum equal-prior testing error is at least
\[
 \frac{3}{160}t^{-3/2} e^{-F(h)} .
\]
\end{lemma}
\begin{proof}
Under the probability law $Q$ proportional to the geometric mean of
the two likelihoods, the cells remain independent. Their probabilities
at logger $i$ are $p_{ij}\sqrt{1-h_j^2}/A_i(h)$, and the rewards are
independent fair signs given the cells. Set $w_j=\operatorname{arctanh}
h_j$ on observed cells, $B=\tfrac12\log(2t-1)$ and $Z=w^\top S$.
The two likelihoods relative to $Q$ are $\exp(-F(h)\pm Z)$. The
optimal error is therefore
\[
 \tfrac12 e^{-F(h)} \E_Q e^{-|Z|}.
\]
Each summand in $Z$ is bounded by $B$. For a single draw with
$A=A_i(h)\ge1/2$ its second moment is at most
$2\E_Q(\cosh w_J-1)=2(A^{-1}-1)\le4(-\log A)$. For $A<1/2$
use $B^2\le 2B^2(-\log A)$. As $B\ge1$, the variance of $Z$ is
at most $4 B^2t$. Hence $Q(|Z|\le4B\sqrt t)\ge3/4$.

Condition on the cells. For each $a\ge B$, paths ending in
$[a,a+B]$ must first reach $a/2$ at some partial sum
$z\in[a/2,a/2+B]$. Reverse all subsequent signs. This preserves
probability and is injective since the first crossing can be
recovered. The reflected endpoint $2z-Z$ belongs to $[-B,2B]$.
Negative intervals are handled by symmetry. Thus each of at most
$10\sqrt t$ intervals of width $B$ covering $[-4B\sqrt t,4B\sqrt t]$
on a grid through zero has probability at most $Q(|Z|\le2B)$,
also after unconditioning. Consequently
\[
 \E_Q e^{-|Z|}\ge e^{-2B}\,\frac{3}{40\sqrt t}
                  \ge\frac{3}{80t^{3/2}}.
\]
\end{proof}

\begin{proof}[Lower bound in Theorem~\ref{main}]
Let $h_*$ maximize \eqref{rho} at $s$, and take $h=(1-1/t)h_*$.
Lemma~\ref{test} gives testing error strictly greater than $e^{-t}$
since $3e^5/160>1$. Any estimator with radius strictly below
$\mu^\top h$ at that confidence would distinguish the two means
by its sign, a contradiction. Apply $\rho(s)\ge\sqrt{s/t}\rho(t)$.
\end{proof}

\section{Sharpness and computation}

\begin{proposition}\label{sharp}
For one cell, $K=[-1,1]$, $\mu=1$ and $n=\lceil t^4\rceil$,
\[
 \frac{R(t)}{\rho(t)}=1-\frac{\log t}{4t}+O(1/t).
\]
\end{proposition}
\begin{proof}
Here $\rho(t)=\sqrt{1-e^{-2t/n}}$. For the lower bound set
$u=t-\tfrac12\log t-C$ and take $h=\rho(u)$ for a sufficiently
large absolute $C$. In the preceding proof $Q$ now gives
$Z=(\operatorname{arctanh}h)\sum_{i=1}^n\epsilon_i$ for fair signs.
The probability of $|Z|\le1$ is at least $c/\sqrt t$.
Indeed $\operatorname{arctanh}h\asymp\sqrt{t/n}$ and each attainable
sign sum in $[-\sqrt n,\sqrt n]$ has mass at least $c'/\sqrt n$
by Stirling's bounds. The testing error is greater than $e^{-t}$,
so $R(t)\ge\rho(u)$.

For the reverse inequality independently round each reward to a
sign with the same conditional mean, and average. The number of
positive signs is binomial with success probability $p=(1+\theta)/2$.
For $r=\sqrt{2(t-\tfrac12\log t+C)/n}$ set $q=p+r/2$. When $q>1$
the upper deviation is impossible. Otherwise its probability is
at most $e^{-nD(q\|p)}$ by exponential Markov, with $D$ binary
relative entropy. For $p$ outside $[1/4,3/4]$ and small $r$ the
second derivative $1/(x(1-x))$ on the segment gives
$D(q\|p)\ge (1+c)r^2/2$ for an absolute $c>0$, with degenerate
laws immediate. Inside this interval $D(q\|p)\ge r^2/2$. Changing
measure to the binomial law at $q$ adds the factor
\[
 \sum_{j\ge nq}\Prob_q(N=j)e^{-\beta(j-nq)}
 \le \frac{C'}{\sqrt n(1-e^{-\beta})}\le C''/\sqrt t ,
\]
where $\beta=\log(q(1-p)/(p(1-q)))\ge2r$ and the binomial
mass bound follows from Stirling's formula. Apply
the same argument to negative signs. For large enough $C$ these
bounds give $R(t)\le r$. Expansion proves the assertion.
\end{proof}

For $K=[-1,1]^d$, \eqref{bound} is minimized over $w$ at
$w_j=\operatorname{arsinh}(\lambda\mu_j/b_j)$ for $b_j>0$.
Indeed it minimizes $b_j\cosh w_j+|b_j\sinh w_j-\lambda\mu_j|$
by the one-sided derivatives, giving $\sqrt{b_j^2+\lambda^2\mu_j^2}$,
also the value for $b_j=0$. Thus only $l+1$ positive scalars are
needed for the certificate. For one logger solve
\[
 \sum_{j:p_j>0}\frac{p_j}{\sqrt{1+(\eta\mu_j/p_j)^2}}=e^{-u/n}
\]
and take $a=e^{-u/n}$ and $\lambda=n\eta/a$. Indeed $h_j=\tanh w_j$
on observed cells, $h_j=\operatorname{sign}\mu_j$ elsewhere satisfy
the maximizing conditions above. If the right side is at most
$\sum_{j:\mu_j=0}p_j$, the zero estimate already attains $\rho(u)$.
The companion code gives both the scalar solve and the general
certificate, retaining the unsupported mass in the latter.

\section{Choosing the logging distribution}

Suppose now that on each of $n$ rounds we may choose a logger from a finite list of cell distributions $p_i$, using the preceding observations and private randomness. Given the past and the chosen logger, the next cell follows its specified law and the bounded reward has the specified conditional mean. Denote the minimax confidence radius allowing all such policies by $R_{\rm ad}(t)$. Put
\[
 \rho_*(u)=\max\{\mu^th:h\in K,\ A_i(h)\ge e^{-u/n}\text{ for every }i\}.
\]
In controlled binary testing, open-loop control can attain the optimal fixed-sample error exponent \cite{NAV}. Here the design must estimate one functional over a whole class. We compare it with adaptive designs at finite confidence, uniformly as the experiment and class change.

\begin{theorem}\label{adaptive}
For every $u>0$ the smallest single-logger modulus among mixtures of the available loggers is $\rho_*(u)$. There is a minimizing mixture using at most $d$ loggers. For $t$ sufficiently large put
\[
 B=\tfrac12\log(2t-1),\qquad R=(200Bt)^{1/3},\qquad s=t-3R .
\]
Then
\[
 (1-1/t)\sqrt{s/t}\,\rho_*(t)
 \le R_{\rm ad}(t)\le \rho_*(t+\log2)
 \le\sqrt{1+(\log2)/t}\,\rho_*(t).
\]
Thus a fixed mixture incurs at most a relative $O((\log t)^{1/3}/t^{2/3})$ loss when the radius is positive.
\end{theorem}
\begin{proof}
Write $a=e^{-u/n}$. Slater's condition at zero gives an optimal vector of nonnegative multipliers $\lambda$ with
\[
 \rho_*(u)=\max_{h\in K}
 \left\{\mu^th+\sum_i\lambda_i(A_i(h)-a)\right\}.
\]
If the multiplier sum is positive, normalize it to get mixture probabilities. The objective dominates $\mu^th$ on the mixture's feasible set, so the mixture modulus is at most $\rho_*(u)$. The reverse inequality holds for every mixture by inclusion. At zero multiplier sum every mixture works. Since logger probabilities lie on an affine hyperplane of dimension $d-1$, Carath\'eodory's theorem gives the support bound.

Use this mixture independently each round and ignore the logger identities in Proposition~\ref{certificate}. The exponential moment calculation iterates conditionally since all one-step inequalities hold given the past. This gives the upper bound. The scaling inequalities for $\rho_*$ follow by applying the fixed-logger scaling to every constraint.

For the converse take a maximizer at $s$ and shrink it by $1-1/t$, obtaining $h$. Compare binary rewards at $\pm h$. Under the midpoint experiment use the same policy kernels, but at logger $i$ sample cell $j$ with probability $p_{ij}\sqrt{1-h_j^2}/A_i(h)$, followed by a fair sign. As in Lemma~\ref{test}, write $Z$ for the sum of sign times $\operatorname{arctanh} h_j$. The two likelihood ratios now equal $\exp(\pm Z)\prod_{\rm rounds} A_i(h)$, since the policy kernels cancel on every path. Hence the Bayes error is at least $\tfrac12e^{-s}\E e^{-|Z|}$ under this midpoint experiment.

The increments are conditionally symmetric and bounded by $B$. For an increment $D$ the conditional mean of $\cosh D$ is $1/A_i(h)\le e^{s/n}$. Concavity of $x\mapsto\operatorname{arcosh}^2 x$ on $[1,\infty)$ follows by differentiating and using $\tanh v\le v$. Thus, for $x=s/n$ and $B\ge1$,
\[
 \E[D^2\mid\text{past}]\le\min\{B^2,\operatorname{arcosh}^2(e^x)\}\le 8Bx .
\]
For $x\le1$ use $\cosh v\ge1+v^2/2$ and $e^x-1\le2x$. For $1<x<B$ use $\operatorname{arcosh}(e^x)\le x+\log 2$ and otherwise use the cap.

To handle dependence of future loggers on the signs, put
$\phi(z)=\cos(\pi z/(2R))\ind_{\{|z|\le R\}}$. For $|z|\le R$ and $B\le R$, truncating this cosine after a step can only increase its value. By conditional symmetry and $\cos v\ge1-v^2/2$,
\[
 \E[\phi(z+D)\mid\text{past}]\ge(1-\eta)\phi(z),\qquad
 \eta=\frac{\pi^2}{8R^2}\min(B^2,8Bs/n).
\]
For $|z|>R$ use nonnegativity. For large $t$ we have $\eta\le1/2$. Iterating gives
\[
 \E e^{-|Z|}\ge e^{-R}(1-\eta)^n
 \ge\exp(-R-2\pi^2 Bs/R^2)\ge e^{-2R}.
\]
The Bayes error exceeds $e^{-t}$, ruling out radius strictly below $\mu^t h$. This proves the lower bound.
\end{proof}

For the full box of means the dual calculation is particularly simple. If $z=\sum_i\lambda_i p_i$, maximize separately in each coordinate to obtain the convex design objective
\[
 \min_{\lambda\ge0}
     \sum_j\sqrt{\mu_j^2+z_j^2}-e^{-u/n}\sum_i\lambda_i .
\]
A candidate mixture can always be checked by the one-logger scalar solve, so approximate optimization need not compromise the validity of the radius.


\begin{thebibliography}{9}
\bibitem{JN} A. Juditsky and A. Nemirovski, \emph{Nonparametric estimation by convex programming}, Ann. Statist. 37 (2009), \href{https://doi.org/10.1214/08-AOS654}{doi:10.1214/08-AOS654}.
\bibitem{M} W. Mou, P. Ding, M. J. Wainwright and P. L. Bartlett, \emph{Kernel-based off-policy estimation without overlap: instance optimality beyond semiparametric efficiency}, arXiv:2301.06240 (2023).
\bibitem{W} Y.-X. Wang, A. Agarwal and M. Dud\'ik, \emph{Optimal and adaptive off-policy evaluation in contextual bandits}, Proc. Mach. Learn. Res. 70 (2017), 3589--3597.
\bibitem{NAV} S. Nitinawarat, G. K. Atia and V. V. Veeravalli, \emph{Controlled sensing for multihypothesis testing}, arXiv:1205.0858 (2012).
\end{thebibliography}
\end{document}